\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH,pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\key}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\avg}[1]{\left\langle #1\right\rangle}
\title[An unbounded error in Riemann's wave separation formula]{Riemann's Wave Separation Formula Can Be\\Wrong by an Arbitrarily Large Factor}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026\quad\textnormal{DOI }\href{https://doi.org/10.5281/zenodo.25811854}{10.5281/zenodo.25811854}}
\subjclass[2020]{Primary 35L65. Secondary 35L45, 76N15, 01A55}
\keywords{Bernhard Riemann, nonlinear acoustics, isentropic Euler equations, Riemann invariants, wave separation, Lean 4}
\begin{document}
\begin{abstract}
In 1860 Riemann gave a formula for the time at which two opposite air waves separate. It assigns constant speeds to the inner edges, although his own equations make them vary, as Christoffel observed in 1861. For small pulses in a gas initially at rest, the first-order relative timing error depends only on excess mass. For expanding flows of a polytropic gas with $1<\gamma<3$, classical solutions are known to exist for all time. We show that separation occurs in finite time exactly below the vacuum threshold. We express the time as a Legendre integral and determine its exact range at fixed exterior states. Riemann's formula can exceed the true time by any factor, even in strictly subsonic flow.
\end{abstract}
\maketitle
\section{The two inner edges}
Suppose that a gas is initially in a constant state on either side of an interval $(a,b)$. How long do the two families of waves overlap? Write $u$ for velocity, $c=\sqrt{p'(\rho)}$ for sound speed and $1,2$ for the left and right exterior states. In \S4 Riemann \cite[p.~51]{r60} assigns the rear edge of the right-going disturbance velocity $u_1+c_1$ and the front edge of the left-going disturbance velocity $u_2-c_2$. With $L=b-a$ and $V=c_1+c_2+u_1-u_2$, these speeds give
\begin{equation}\label{rule}
 T_{\rm R}=L/V \qquad (V>0).
\end{equation}
We add $V>0$ so the proposed lines meet at positive time. Riemann states no such restriction. The original printing gives $V/L$, with dimensions of inverse time. The collected edition \cite[p.~152]{r76} reverses the fraction. Both retain the same velocities. The unbounded overestimate in \S3 concerns \eqref{rule}.
\vspace{-6.5pt}\begin{center}
\begin{tabular}{c}
\includegraphics[height=0.36in]{1860.png}\\[-1pt]
\footnotesize G\"ottingen, 1860, p.~51\\[6pt]
\includegraphics[height=0.36in]{1876.png}\\[-1pt]
\footnotesize Leipzig, 1876, p.~152
\end{tabular}
\end{center}\vspace{3pt}
In \S1 Riemann says that the speed of a given value of $r$ will depend at each instant on the value of $s$ it encounters (\emph{in jedem Augenblicke von dem Werthe von $s$ abh\"angen}, \cite[p.~47]{r60}). Section~4 invokes \S1 but substitutes the exterior state. Only one invariant on each inner edge comes from that state. The other comes from the interior.

Theorem~\ref{poly} gives the separation time for expanding polytropic flows as a Legendre integral of the initial velocity and determines every attainable time at fixed exterior states. The same integral gives exact times for pulses in resting air. For any smooth pressure law with positive derivative, Theorem~\ref{mass} shows that the first-order error for small resting pulses depends only on excess mass.

\section{What Christoffel corrected}
\key{The two claims.} Riemann's own announcement of 1859 says that a localized disturbance separates into two waves after a finite time \cite[pp.~166--167]{notice}. He explicitly omits the laws governing the motion before separation. In the memoir he goes further. Both printings say \emph{Nach Verlauf der Zeit} $[\ldots]$ \emph{fallen daher beide Gebiete auseinander} \cite[p.~51]{r60}, \cite[p.~152]{r76}. After the stated time the regions separate. The brackets stand for the respective fractions shown in \S1. Neither text calls the time approximate. Betti \cite[p.~4 of the reprint]{betti} also assigns the exterior speeds to the inner edges.

\key{The correction in 1861.} Christoffel's report appeared in 1861 in the volume covering 1859. On pp.~125--126 he follows the lower boundary of the interval in which $r$ varies \cite{chr}. There $r=r_1$ encounters changing values of $s$. The speed of that boundary therefore varies. To find when this boundary meets the last varying value of $s$, he says, one must integrate the differential equations. He describes the constant region that follows but gives no formula for the time. His discussion of shocks on pp.~129--130 lists three cases without reproducing the disputed squared inequality in Riemann's Art.~6 \cite{shock}.

\key{The text and the textbook.} The collected editions of 1876 and 1892 print $L/V$ and retain both speed assignments \cite[p.~152]{r76}, \cite[p.~163]{r92}. Neither flags the error beside Art.~4. The note on pp.~179--181 of the second edition refers to p.~172 and concerns the auxiliary function of Art.~8. The speed assignments survive in the English translation \cite[Art.~4, p.~151]{eng}.

In his 1901 textbook Weber \cite[pp.~470, 515--518]{web} draws the boundaries $\alpha\xi$ and $\beta\xi$ as curves (Fig.~85). In a footnote on p.~518 he credits Christoffel with observing that Riemann's Art.~4 wrongly treated them as straight lines. The editions do not establish when Weber learned of this correction. Weber distinguishes unequal exterior states from a single resting exterior. Both pulses in \S\ref{rest} have the latter and remain classical through separation.

H\"older \cite[\S1]{holder} mentions Christoffel's report in tracing the development of discontinuity waves. In that passage he does not discuss the correction to the timing rule in Art.~4. Atkinson \cite[abstract]{atk} discusses Christoffel's two papers of 1877 on discontinuities. Here the issue arises before a shock forms. Taniuti \cite[pp.~6--7]{taniuti} describes the end of overlap and Lighthill \cite[Fig.~27 and text]{light} locates it at the intersection of two state-dependent characteristics. Senashov and Yakhno \cite{sen} develop the conservation-law method. Shiryaeva and Zhukov \cite[Eq.~(3.7)]{shir} give an integral for the intersection time. Jenssen \cite{jen} treats two centered rarefactions and Isoard, Pavloff and Kamchatnov \cite{iso} study nonlinear pulses.

\section{Separation times at fixed exterior states}
Take $p(\rho)=\rho^\gamma/\gamma$ with $1<\gamma<3$ and write $c=\rho^\theta$ for sound speed. Initially $\rho_0=1$ and $u_0=w\in\mathcal A_v$, where $v>0$. The class $\mathcal A_v$ consists of $C^1$ functions equal to $-v$ on $(-\infty,0]$, strictly increasing on $[0,2]$ and equal to $v$ on $[2,\infty)$. Write $\avg{g}=\tfrac12\int_0^2g(x)\,dx$ and set
\[
 \theta=(\gamma-1)/2,\quad k=(1-\theta)/(2\theta),\quad
 A=1-\theta v,\quad h=A/\theta,\quad c=\rho^\theta .
\]
The invariants $R=u+c/\theta$ and $S=u-c/\theta$ travel at $\lambda=\alpha R+\beta S$ and $\mu=\beta R+\alpha S$, respectively, where $\alpha=(1+\theta)/2$ and $\beta=(1-\theta)/2$.
Let $X$ be the $\lambda$-characteristic from $0$, and $Y$ the $\mu$-characteristic from $2$. Before a shock each characteristic flow preserves order. Thus $X$ bounds the left constant region for $R$, and $Y$ bounds the right constant region for $S$, provided each initial invariant varies up to the corresponding endpoint. Their first meeting time $T$ marks the end of overlap. Immediately afterwards both invariants are constant between $Y$ and $X$.

\key{Global existence.} Chen, Pan and Zhu \cite[Assumption~2.1 and Theorem~2.3]{cpz} give the global classical existence criterion for the isentropic $p$-system. It applies directly here. Initial specific volume is one, so the initial mass coordinate agrees with distance up to translation. Both initial invariants have derivative $w'\ge0$, the data have bounded $C^1$ norm, and there is no compression.

For completeness we give the estimates in Eulerian coordinates. Along a $\lambda$-characteristic the derivative of $R_x$ is $-(\alpha R_x+\beta S_x)R_x$ and along a $\mu$-characteristic that of $S_x$ is $-(\beta R_x+\alpha S_x)S_x$. For $C^1$ data this calculation requires no second derivatives of $R$ or $S$. For instance, for the forward characteristic $x(t,\xi)$ starting at $\xi$, differentiation of $R(x(t,\xi),t)=R_0(\xi)$ gives
\[
 R_x(x(t,\xi),t)\exp\left(\int_0^t(\alpha R_x+\beta S_x)(x(s,\xi),s)\,ds\right)=w'(\xi).
\]
The corresponding identity for $S_x$ interchanges $\alpha,\beta$. Each exponential is positive. Thus both slopes remain nonnegative, and since $\alpha,\beta>0$, neither slope increases along its family.

Write $B=\|w'\|_\infty$. Since $0\le u_x\le B$, the continuity equation along a particle path gives $e^{-Bt}\le\rho\le1$. Transport bounds both invariants. On each finite time strip the state therefore stays in a compact subset of the strictly hyperbolic region with bounded spatial derivatives. These bounds hold along the entire flow since the characteristic and particle speeds are bounded. The local $C^1$ existence theorem can therefore be restarted with a uniform lifespan on each such strip. See Li and Yu \cite[Theorem~4.1, p.~66]{liyu} for local existence and \cite[proof of Theorem~2.3]{cpz} for this continuation argument.

The vacuum criterion already identifies the threshold. In the notation of Chen and Young \cite[Theorem~2 and (1.5)]{cy}, the end values of $mz$ are both $1/\theta$ for our unit exterior densities. The velocity jump is $2v$, so their vacuum condition reads $2v\ge 2/\theta$. See also Young \cite[\S4.1]{young} on the interaction of rarefactions. We ask how much the time can vary on the finite side of this threshold when both exterior states are held fixed.

For the sharpness assertion use $x_+=\max(x,0)$ and set
\[
 y=-1+x_+^2-2(x-1)_+^2+(x-2)_+^2,\qquad
 w_\sigma=\frac{v\sqrt{\sigma}\,y}{\sqrt{(1-\sigma)(1-y^2)+\sigma y^2}},
 \quad 0<\sigma<1 .
\]
Here $y$ increases strictly from $-1$ to $1$ on $[0,2]$ and is constant outside. The derivative of $w_\sigma$ is $v\sqrt{\sigma}(1-\sigma)y'$ divided by the cube of the displayed denominator. Thus $w_\sigma\in\mathcal A_v$.

\begin{thm}\label{poly}
The inner edges meet in finite time if and only if $v<1/\theta$. In that case, writing $P_k$ for the Legendre function regular at $1$ with $P_k(1)=1$, we have
\begin{equation}\label{leg}
 T=A^{-k-1}\left\langle P_k\left(\frac{1+A^2-\theta^2w^2}{2A}\right)\right\rangle .
\end{equation}
At fixed $v$ in this range the attainable times fill exactly the interval
\[
 \left(A^{-k-1},\ A^{-k-1}P_k\big((A+A^{-1})/2\big)\right).
\]
The family $w_\sigma$ realizes each time in this interval exactly once.
\end{thm}
\begin{proof}
At a meeting we must have $R=h$ and $S=-h$, so $c=A$. This excludes a finite meeting for $A\le0$, including equality. When $A>0$ the derivative of $Y-X$ at a contact is $-2A<0$. A second contact would require a crossing in the other direction, so the first meeting ends the overlap permanently.

Suppose now that $A>0$. We will prove that the edges meet even if their initial velocities point outwards. The key is a positive density whose integral between the edges decreases at a constant rate.
\key{The regular solution.} At $z=1$ take the convergent series
\[
 P_k(z)=\sum_{n\ge0}\frac{(-k)_n(k+1)_n}{(n!)^2}\left(\frac{1-z}{2}\right)^n,
 \qquad |1-z|<2,
\]
where $(a)_n$ is the rising factorial. Substitution gives the Legendre equation below. The leading coefficient of the differential equation is nonzero on $(1,\infty)$, so ordinary linear continuation over compact subintervals extends this solution uniquely along the whole ray. No convergence of the initial series at large $z$ is required. Section~5 of the supplement gives a second construction, directly on $[1,\infty)$, used in Lean.

Integrating the Legendre equation from $1$ yields
\[
 (z^2-1)P_k'(z)=k(k+1)\int_1^z P_k(y)\,dy .
\]
A first zero above $1$ is impossible since the function would be increasing up to that zero. Thus $P_k$ is positive and strictly increasing on $[1,\infty)$.

\key{Proof of the formula.} Transport gives $R\ge h$ and $S\le-h$. In this region define
\[
 z=\frac{h^2-RS}{h(R-S)},\qquad
 D=\left(\frac{R-S}{2h}\right)^k P_k(z).
\]
Here $z-1=(R-h)(-S-h)/(h(R-S))\ge0$. The identities $(R-S)^2 z_Rz_S=1-z^2$ and $(R-S)^2z_{RS}=-2z$ reduce
\[
 D_{RS}=\frac{k}{R-S}(D_S-D_R)
\]
to $(1-z^2)P_k''-2zP_k'+k(k+1)P_k=0$. This is exactly the compatibility condition for $Q_R=\lambda D_R$, $Q_S=\mu D_S$. The quadrant is convex, so integration defines $Q$ there, normalized by $Q(h,-h)=0$. Regularity at $z=1$ gives the same derivatives on its sides. The chain rule gives $D_t+Q_x=0$. On $R=h$, $z=1$ and $D_S=-kD/(h-S)$, hence
\[
 \partial_S(Q-\lambda D)=-\theta(h-S)D_S-\beta D=0.
\]

On $S=-h$, $D_R=kD/(R+h)$ and $\partial_R(Q-\mu D)=\theta(R+h)D_R-\beta D=0$. At the corner the two relative fluxes are $-A$ and $A$. Equivalently the closed form $D\,dx-Q\,dt$ has a potential $U$ on the space-time half-plane. Along $X$ its derivative is $A$ and along $Y$ it is $-A$. Subtracting the two values of $U$ gives, strictly before first contact,
\[
 0<\int_{X(t)}^{Y(t)}D\,dx=\int_0^2 D_0\,dx-2At .
\]
The right side reaches zero in finite time. The edges must therefore meet by that time. At their first meeting the integral vanishes by continuity. Hence $T=\avg{D_0}/A$. Substituting $R_0=w+1/\theta$ and $S_0=w-1/\theta$ gives \eqref{leg}.

\key{Attainability.} The argument of $P_k$ in \eqref{leg} ranges from $1$ at the endpoints to $(A+A^{-1})/2$ at the unique zero of $w$. Neither extreme is attained by the mean. For $w_\sigma$, set $q=w_\sigma^2/v^2$. Wherever $0<y^2<1$,
\[
 \frac{\partial q}{\partial\sigma}
 =\frac{y^2(1-y^2)}{((1-\sigma)(1-y^2)+\sigma y^2)^2}>0 .
\]
Thus $q$ increases strictly almost everywhere, from $0$ to $1$, and the time decreases strictly. The integrand tends almost everywhere to its upper extreme as $\sigma\downarrow0$ and its lower extreme as $\sigma\uparrow1$. The upper extreme is a constant majorant, so dominated convergence gives continuity and both endpoint limits. Each intermediate time occurs for exactly one $\sigma$.
\end{proof}
\key{An arbitrarily large factor.} For $v<1$, transport gives $\lambda\ge1-v$ and $\mu\le v-1$, so the flow is strictly subsonic. Write $B(a)=a^{-k-1}P_k((a+a^{-1})/2)$. Both positive factors decrease on $(0,1)$, so $T<B(1-\theta)$, uniformly in the profile and in $0<v<1$. For any $K>0$ take
\[
 v=\frac{K B(1-\theta)}{1+K B(1-\theta)}.
\]
Then $T_{\rm R}=1+K B(1-\theta)>KT$. This gives a subsonic example for every exponent in the theorem.
\subsection*{Comparison with the classical integrals}
 The characteristic integral is classical \cite{r60,sen,shir}. In particular, for shallow water ($\gamma=2$), put $(R^1,R^2)=(w-2,w+2)$ and $(r^1,r^2)=(-2A,2A)$ in \cite[(4.10), (7.7), (7.10)]{shir}. The hypergeometric argument is $(w^2-v^2)/(16A)=(1-z)/2$. Writing the differences with the positive orientation gives the prefactor $A^{-3/2}$ in the mean. This is \eqref{leg} at $k=1/2$.

For general $k$ one can recover the kernel directly from Riemann's equations. Use $r=R/2$, $s=-S/2$ and denote the two targets by $a,b$ to avoid confusion with the sound speed $A$. Riemann's coefficient on p.~62 is $-k/(r+s)$. His auxiliary problem on p.~64 becomes
\[
 (r+s)\omega_{rs}=k(\omega_r+\omega_s+1),\qquad
 \omega(a,s)=\omega(r,b)=0.
\]
The time integrand $J=1-\omega_a-\omega_b$ satisfies $(r+s)J_{rs}=k(J_r+J_s)$. Target differentiation is justified by translating the corner to the origin. On each small rectangle the two integral equations for the first derivatives have a contraction constant $2k\ell/(a+b)<1$ uniformly for nearby targets after shrinking $\ell$. Differentiating the convergent iteration is valid since its derivative series is bounded by a constant times $\sum_{n\ge1}n q^{n-1}$ for some $q<1$.

On $r=a$ we have $\omega_b=\omega_s=0$ and $\omega_a=-\omega_r$. Hence $J=1+\omega_r$ there, with $(a+s)J_s=kJ$ and corner value $1$. By symmetry the two boundary values are
\[
 J(a,s)=\left(\frac{a+s}{a+b}\right)^k,\qquad
 J(r,b)=\left(\frac{r+b}{a+b}\right)^k .
\]
At $a=b=h/2$ the function $D(2r,-2s)$ above solves this same problem. Integrating the mixed derivative of the difference along each coordinate gives a bound on the maximum of its two first derivatives by $2k\ell/(a+b)$ times that maximum on a rectangle of side lengths at most $\ell$. Choose $2k\ell<a+b$ and tile from the lower left corner to obtain uniqueness, so $J=D$. This explains why the time integral involves $P_k$ although the hypergeometric function with upper parameters $(1-k,k)$ on pp.~62--63 corresponds to $P_{k-1}$. The additional conclusion here is the exact image of the time functional on $\mathcal A_v$. Uniqueness of the parameter $\sigma$ holds in the specified family only. For example $w(x)$ and $-w(2-x)$ have the same time, and need not be equal.

\section{Two velocity moments from Riemann's integrals}
In dimensionless units take $[a,b]=[0,2]$, $p(\rho)=3\rho^{5/3}/5$ and $c=\rho^{1/3}$. The isentropic Euler equations become
\begin{equation}\label{gas}
 u_t+u u_x+3c c_x=0,\qquad c_t+u c_x+\tfrac13 c u_x=0.
\end{equation}
Set $R=u+3c$, $S=u-3c$. These are $2r$ and $-2s$ in Riemann's notation with a suitable additive normalization. They satisfy
\begin{equation}\label{diag}
 R_t+\lambda R_x=0,\qquad S_t+\mu S_x=0,\qquad
 \lambda=\frac{2R+S}3=u+c,\quad \mu=\frac{R+2S}3=u-c.
\end{equation}
For the expanding data of \S3 set $h=3-v$ in this section.

\begin{cor}\label{answer}
If $0<v<3$, the first meeting occurs at
\begin{equation}\label{moment}
 T=\frac{3}{4h^3}\bigl(2(h^2+9)-M(w)\bigr),\qquad
 M(w)=\int_0^2w(y)^2\,dy .
\end{equation}
The attainable times form the interval $(9/h^2,3(h^2+9)/(2h^3))$.
\end{cor}
\begin{proof}
In Theorem~\ref{poly} take $\theta=1/3$, $A=h/3$ and $k=1$. Substituting $P_1(z)=z$ gives both assertions.
\end{proof}

In Art.~10 of the same memoir Riemann determines the intersection of two characteristics from integrals along the initial line \cite[pp.~63--64, eq.~(2)]{r60}. 

Use Riemann's normalization $r=R/2$, $s=-S/2$. Thus $r+s=3c$ and $r-s=u$. In this calculation only, denote the target values $r',s'$ by $A,B$ and set $H=A+B$. The initial curve and the target at the inner edges are
\[
 r(y)=\frac{3+w(y)}2,\qquad s(y)=\frac{3-w(y)}2,\qquad A=B=h/2 .
\]
The characteristic from $0$ fixes $r=A$ and that from $2$ fixes $s=B$. The target velocity is $A-B$ and its sound speed is $c_*=H/3$.

Riemann's coefficient $m$ on p.~62 is $(1/2-1/(\gamma-1))/(r+s)$ for a polytropic exponent $\gamma$. At $\gamma=5/3$ it is $-1/(r+s)$. His auxiliary function on p.~64 therefore satisfies
\[
 \omega_{rs}=\frac{\omega_r+\omega_s+1}{r+s},\qquad
 \omega(A,s)=\omega(r,B)=0.
\]
The solution is particularly simple,
\[
 \omega(r,s;A,B)=\frac{(r-A)(s-B)}{H}.
\]
Indeed the mixed derivative is $1/H$ and the numerator on the right is $(r+s)/H$. For uniqueness let $z$ be the difference of two solutions. On a rectangle with lower left corner $(A,B)$ and side lengths at most $\ell$, integrate $z_{rs}$ along each coordinate. The boundary data give $\max(\|z_r\|_\infty,\|z_s\|_\infty)\le (2\ell/H)\max(\|z_r\|_\infty,\|z_s\|_\infty)$. Taking $2\ell<H$ proves equality of the solutions there. Tiling the characteristic rectangle by such small rectangles propagates the conclusion from the lower and left sides.

Let $x_*$ be the meeting position. Riemann's two formulas, with target derivatives taken at fixed $r,s$, now read
\begin{align*}
 x_*-(A-B+c_*)T &= \int_0^2\omega_A\,dy,\\
 x_*-(A-B-c_*)T &= 2-\int_0^2\omega_B\,dy.
\end{align*}
Subtracting the first from the second eliminates $x_*$. Since $r+s=3$ initially,
\[
 2c_* T=\int_0^2(1-\omega_A-\omega_B)\,dy,\qquad
 1-\omega_A-\omega_B=\frac{3H+2(r-A)(s-B)}{H^2}.
\]
Here $2(r-A)(s-B)=(v^2-w^2)/2$ and $6h+v^2=h^2+9$. Consequently
\[
 T=\frac{3}{4h^3}\int_0^2(h^2+9-w(y)^2)\,dy,
\]
as in \eqref{moment}. Adding the two equations gives the meeting position. Indeed, $\omega_A-\omega_B=(r-s)/h=w/h$ at $A=B=h/2$, so
\[
 x_*=1+\frac{1}{2h}\int_0^2 w(y)\,dy.
\]
Thus the position determines the mean velocity and the time determines the mean square velocity.

\key{Initially diverging edges.} For $w=vy$ with $y$ from \S3, symmetry gives $x_*=1$ and $M(w)=2v^2\int_0^1(1-x^2)^2\,dx=16v^2/15$. At $v=5/4$ the edges initially move apart. Here $h=7/4$, so $T=22/7$, with inward speeds $7/12$ at contact. The 1876 quotient gives $-4$ if extrapolated to this case. The unbounded factor in \S3 uses only positive closing speeds.

\section{A gas initially at rest}\label{rest}
\key{One density for both problems.} Take $1<\gamma<3$, $u_0=0$ and $c_0=1+\varepsilon f$, where $f$ is $C^1$, positive on $(0,2)$ and zero outside. Both printed rules give $1$. For sufficiently small $|\varepsilon|$ the exact time is
\[
 T=\avg{c_0^k P_k\!\left(\frac{c_0+c_0^{-1}}2\right)} .
\]
Indeed, set $h=1/\theta$ in the density of \S3, so $A=1$. Transport confines $(R,S)$ to a small rectangle about $(h,-h)$. Although $z$ may fall below $1$, the series at $1$ defines $P_k$ on both sides. The compatibility calculation therefore gives a flux throughout the rectangle. On $X$ we have $R=h$ and on $Y$ we have $S=-h$. The relative fluxes are again $-1$ and $1$. Integrating to contact gives $T=\avg{D_0}$, as claimed. Since $z_0-1=(c_0-1)^2/(2c_0)$, the linear term is $k\varepsilon\avg{f}$. In density variables its coefficient is $k\theta=(3-\gamma)/4$, in agreement with Theorem~\ref{mass}.

\key{Smoothness through contact.} Put $\delta=|\varepsilon|\|f\|_\infty$ and $M=\max(\|R_x\|_\infty,\|S_x\|_\infty)$. The characteristic identities of \S3 give
\[
 M(t)\le M(0)+\int_0^t M(s)^2\,ds,\qquad
 M(t)\le\frac{M(0)}{1-tM(0)},\qquad M(0)=|\varepsilon|\|f'\|_\infty/\theta ,
\]
while the denominator is positive, by scalar comparison. Transport gives $|c-1|\le\delta$, $|u|\le\delta/\theta$. On the edges $X'=\alpha h+\beta S$ and $Y'=\beta R-\alpha h$, so $X'-Y'\ge2(1-k\delta)$. For fixed $\gamma$ and small $|\varepsilon|$ the continuation argument of \S3 \cite[Theorem~4.1, p.~66]{liyu} thus gives a classical solution past contact.

\key{Air and a monatomic gas.} Take $f=\sin^4(\pi x/2)$ on $[0,2]$, extended by zero, and $|\varepsilon|=1/20$. For $\gamma=7/5$ and $5/3$, $M(0)\le\pi/4$ since $\|f'\|_\infty=3\sqrt3\pi/8<\pi$. Thus the solution exists through $6/5<4/\pi$, and $T\le10/9$ since $k\le2$. On this rectangle $|z-1|\le\delta^2/(2-2\delta)$ and both Legendre functions are polynomials. The respective integrands for $k=2,1$ are
\[
 (3c_0^4+2c_0^2+3)/8,\qquad (1+c_0^2)/2 .
\]
Using $\avg{f^j}=\binom{4j}{2j}/16^j$ gives the following times, rounded to eight decimal places.
\begin{center}
\begin{tabular}{cccc}
\toprule
$\varepsilon$ & Both printed rules & $\gamma=5/3$ & Air ($\gamma=7/5$)\\
\midrule
$-1/20$ & $1$ & $0.98159180$ & $0.96416715$\\
$+1/20$ & $1$ & $1.01909180$ & $1.03925174$\\
\bottomrule
\end{tabular}
\end{center}
The positive pulse still has overlap at the proposed time. Thus even an interpretation of \eqref{rule} as a deadline fails. Both exterior states are identical, and reversing the printed fraction makes no numerical difference here.

\section{The first-order error measures excess mass}
Let $p$ be smooth with $p'>0$ at positive densities. Write $F'=c/\rho$, $H=c-F$, and $C=c(\bar\rho)$ for a fixed density $\bar\rho>0$. Now $R=u+F$ and $S=u-F$ travel at $u+c$ and $u-c$. Let the initial density be $\bar\rho+\eta$, with $\eta$ smooth, zero outside $[0,L]$ and nonzero arbitrarily near both endpoints on the inside. Take $u_0=0$, $T_0=L/(2C)$ and $\delta=\|\eta\|_{C^1(\R)}$.

Su and Mirie \cite{su} calculate the phase shifts of two solitary water waves after a head-on collision. Here the observable is the first meeting of two inner edges in a nondispersive gas. We estimate the error in that time for an arbitrary pressure law satisfying the smoothness and positivity assumptions above.

\begin{thm}\label{mass}
For fixed $L$ and background, as $\delta\to0$ the first meeting of the inner edges satisfies
\begin{equation}\label{linear}
 \frac{T}{T_0}-1=\frac{C/\bar\rho-c'(\bar\rho)}{2C}\,
 \frac{1}{L}\int_0^L\eta(x)\,dx+O(\delta^2).
\end{equation}
\end{thm}
\begin{proof}
Transport confines both invariants to within $O(\delta)$ of their background values. As $F'>0$, this gives $u=O(\delta)$ and $\rho=\bar\rho+O(\delta)$. The slope argument above, with bounded derivatives of the two speeds in invariant coordinates, gives $M(t)\le M(0)/(1-KtM(0))$ for a fixed $K$. Since $M(0)=O(\delta)$, the solution exists through $2T_0$ for small $\delta$. The gap closes at rate $2C+O(\delta)$, so $T=T_0+O(\delta)$.

Write $t=Ts$ for $0\le s\le1$. The opposite characteristics arriving at $X(t)$ and $Y(t)$ started at $Ls+O(\delta)$ and $L(1-s)+O(\delta)$, respectively. Indeed, integrating the two speeds $\pm C+O(\delta)$ forward to an edge and backward along the opposite family gives displacements $\pm 2Ct+O(\delta)$ from the corresponding endpoint. Replacing either footpoint by its leading term changes $\eta$ by $O(\delta^2)$ since $\|\eta'\|_\infty\le\delta$.

Put $q(s)=\eta(Ls)$. At $X$ the initial position $\xi$ of the opposite characteristic satisfies
\[
 2F(\rho_X)=F(\bar\rho)+F(\bar\rho+\eta(\xi)).
\]
Hence $\rho_X=\bar\rho+q(s)/2+O(\delta^2)$, and the same formula with $1-s$ holds at $Y$. The inward speed on either edge is $C+H(\rho_e)-H(\bar\rho)$ at its local density $\rho_e$. Consequently $g(s)=(Y(Ts)-X(Ts))/L$ satisfies
\[
 g'(s)=-\frac T{T_0}-\frac{H'(\bar\rho)}{4C}\big(q(s)+q(1-s)\big)+O(\delta^2).
\]
All errors are uniform. Integrate from $g(0)=1$ to $g(1)=0$ and use $H'=c'-c/\rho$.
\end{proof}

For $p=\rho^\gamma/\gamma$ the coefficient of the mean relative excess density is $(3-\gamma)/4$, hence $2/5$ for the ideal diatomic model. Pulses of zero excess mass have only a second-order error or smaller. If \eqref{rule} holds for every small resting pulse on every background, testing scaled positive bumps forces $c'=c/\rho$ everywhere. Thus $p=B+D\rho^3$ with $D>0$. Conversely, in this case we may choose $F=c$, so the two speeds are the invariants themselves and each edge is straight.
 An independent proof using normalized edge speeds appears in \S1 of the supplement.

\section{Formal verification}
The Lean 4.28.0 archive checks the global construction at $\gamma=5/3$, the exact range of the Legendre integral and both rational air integrals. For air, given the regular flow and edge data in \S4 of the supplement, Lean derives conservation and first contact at the stated times. For general $\gamma$ the clock proof assumes the flow and conservation identities. Existence and continuation for general data, the resting-pulse lifespan and the small-pulse trace estimates remain paper proofs. See also \S5 of the supplement.

\par\medskip\noindent\begin{minipage}{\linewidth}
{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}
\end{minipage}\par
\begingroup
\setlength{\parskip}{0pt}

\endgroup
\end{document}